\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Tr}{\operatorname{Tr}}
\title{Observational identifiability of the Euler contribution to gravitational entropy}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The completed four-dimensional Euler action shifts absolute gravitational entropy without changing smooth fixed-topology dynamics. We show that its unknown coupling is exactly nonidentifiable from normalized topology-preserving observations and smooth generalized-entropy derivatives, and quantify the resulting absolute-entropy ambiguity. A conditional cross-topology observation model identifies the coupling from calibrated relative sector weights, whereas unknown sector-preparation factors restore an exact ambiguity even across multiple settings. The result separates the known topological entropy shift from the extra physical normalization needed to observe it; it does not assume that a gravitational topology sum defines measurable probabilities.
\end{abstract}

\section{Action and observation contract}
Gravitational entropy contains a term proportional to the Euler characteristic when the Einstein action is supplemented by a four-dimensional Euler density. Its value and the role of boundary completion and trace normalization are studied in \cite{tsilioukas,liska}. The present question is operational: if the coefficient is unknown, which records determine it, and which do not? The known additive shift alone does not specify what information an observation supplies.

Set $c_{\mathrm{light}}=k_B=1$ and retain $\hbar$. Let $G>0$ be fixed and $\alpha$ vary in an interval of admissible renormalized couplings (dimension length squared). Fix all other couplings, the matter theory, the regulator, and finite counterterm conventions. Consider the Einstein--matter Lorentzian action with the Euler addition $\alpha\mathcal E_L/(16\pi G)$, including the boundary and corner terms selected by the topological completion. In the corresponding Euclidean prescription, the Chern--Gauss--Bonnet identity for a compact oriented regulated four-manifold $M$ reads
\begin{equation}
 \mathcal E_E=
 \int_M (R^2-4R_{ab}R^{ab}+R_{abcd}R^{abcd})\sqrt{g}\,\dd^4x
       +\text{face and joint terms}=32\pi^2\chi(M).
 \label{euler}
\end{equation}
With statistical weight $\exp(-I_E/\hbar)$, its action contribution and dimensionless coefficient are
\begin{equation}
 I_{E,\alpha}-I_{E,0}=-\frac{2\pi\alpha}{G}\chi(M),
 \qquad k_\alpha=\frac{2\pi\alpha}{G\hbar}.
 \label{weight}
\end{equation}
Thus the weight factor is $\exp(k_\alpha\chi(M))$; the sign agrees with the entropy contribution in \cite[eqs.~(5)--(9)]{tsilioukas}.

Use the intrinsic Jacobson--Myers entropy convention for closed oriented smooth cuts of dimension two $\Sigma$. In the action normalization above the Euler contribution to entropy is
\begin{equation}
 S_{\mathrm{top},\alpha}(\Sigma)=
 \frac{\alpha}{2G\hbar}\int_\Sigma {}^{(2)}R\,\dd A
 = k_\alpha\chi(\Sigma),
 \label{entropy}
\end{equation}
by $\int_\Sigma{}^{(2)}R\,\dd A=4\pi\chi(\Sigma)$. The coefficient follows from the stationary Lovelock entropy integrand $(1+2\alpha\,{}^{(2)}R)/(4G\hbar)$ in \cite[eq.~(6)]{tsilioukas}, and we stipulate the same intrinsic contribution for moving smooth cuts. This is the entropy prescription selected by the null boundary action in \cite[eqs.~(77)--(81)]{liska}. There is a literal factor-of-two inconsistency in the intermediate printed integrals of \cite[eqs.~(78),(80)]{liska}: their $\alpha/4$ coefficient with their own Eq.~(79) gives $\pi\alpha\chi$ in units $G=\hbar=1$, whereas the stated final Eq.~(81) gives $2\pi\alpha\chi$. We use the action normalization and Eq.~\eqref{entropy}, consistent with that final expression. The alternative horizon prescription subtracting the constant, discussed in \cite{liska}, is not the convention being compared here.

The fixed-sector observation contract is as follows.
\begin{enumerate}
 \item Histories between preparation and readout have a fixed regulated differentiable spacetime topology and boundary identification. Cuts vary smoothly without changing their topology. Operators changing the topology, or interference between histories with different Euler numbers, are excluded.
 \item Observations consist of normalized state functionals, outcome probabilities and conditional statistics of a common topology-preserving observable algebra. The normalized preparation of metric and matter degrees of freedom and other couplings are fixed. Continuous dynamical and boost or modular automorphisms are within scope; an independently referenced absolute phase, central boost charge or absolute trace normalization is not.
 \item The experiment may additionally observe smooth shape, time or null derivatives of the generalized entropy and differences along a common fixed-topology family. Absolute entropy, relative statistical weights of distinct topologies and absolute thermodynamic intercepts are not supplied.
\end{enumerate}
For quantum statements assume the common normalized fixed-sector description exists. We do not assert existence of a quantum gravity path integral, or of a particular four-dimensional crossed-product trace. The latter interpretation, when used, requires the matching hypotheses explained below.

\section{Fixed-sector normalization ambiguity}
The boundary completion is essential to the dynamical part of the contract. The Euler density is variationally trivial in the bulk, but an uncompleted subregion can carry nonzero boundary presymplectic terms. To recall the cancellation in \cite[Sec.~VIII.4]{tsilioukas}, write $L_E=c\,\epsilon_{abcd}R^{ab}\wedge R^{cd}$, where $c=\alpha/(16\pi G)$, in connection conventions with this Euler density. For a fixed reference connection $\bar\omega$, let $\xi=\omega-\bar\omega$, $\omega_t=\bar\omega+t\xi$, with curvature $R_t$. The Chern--Weil transgression and corner potential can be written
\begin{align}
 T_E&=2c\int_0^1\epsilon_{abcd}\xi^{ab}\wedge R_t^{cd}\,\dd t,\\
 C_E(\delta)&=c\,\epsilon_{abcd}\xi^{ab}\wedge\delta\omega^{cd}.
\end{align}
Using $\partial_tR_t=D_t\xi$ and $\delta R_t=D_t(t\delta\omega)$, invariance of the pairing and Bianchi identity give
\[
 L_E(\omega)-L_E(\bar\omega)=\dd T_E,\qquad
 \delta T_E=\Theta_E-\dd C_E,\qquad
 \delta C_E(\delta_1,\delta_2)=2c\,\epsilon_{abcd}
         \delta_1\omega^{ab}\wedge\delta_2\omega^{cd}.
\]
Here $\Theta_E$ is the bulk Euler symplectic potential and $\delta$ on $C_E$ denotes its field-space exterior derivative. In particular $\delta\Theta_E=\dd\delta C_E$. With boundary action $-T_E$ and the stated compensating corner term, on a hypersurface $B$
\begin{equation}
 \Omega_E^{\mathrm{completed}}=
    \int_B\delta\Theta_E-\int_{\partial B}\delta C_E=0.
 \label{symp}
\end{equation}
The adapted product-connection version with its face and joint terms is the regulated completion of \cite[eqs.~(40)--(42)]{tsilioukas}; with field-dependent reference the corner formula contains $\delta\omega+\delta\bar\omega$ and the same cancellation for the adapted reference. We restrict to this completion, including the fixed normalization in any justified smooth null limit. Arbitrary other edge actions or singular changes of topology need not satisfy \eqref{symp}. Bulk Euler variation and the completed presymplectic contribution vanish, so the same continuous field equations and reduced symplectic data hold for each $\alpha$ under these hypotheses. Hamiltonian charge variations then agree, and additive central constants in boost generators do not change automorphisms.

\begin{theorem}\label{fixed}
Under the fixed-sector contract, the allowed records have identical laws at any two admissible couplings $\alpha,\alpha'$. For a fixed observed cut and common entropy prescription the absolute generalized entropy changes by
\begin{equation}
 S_{\mathrm{gen},\alpha}(\Sigma)-S_{\mathrm{gen},\alpha'}(\Sigma)
   =\frac{2\pi(\alpha-\alpha')}{G\hbar}\chi(\Sigma).
 \label{alias}
\end{equation}
The same observational equality holds for adaptive sequences of allowed normalized experiments with coupling-independent private randomness. All smooth generalized-entropy derivatives and same-topology entropy differences are unchanged wherever defined.
\end{theorem}

\begin{proof}
Fix a regulated connected observation sector. By \eqref{weight} every Euclidean history in it carries the same extra factor. Whenever the baseline sector functional exists with finite nonzero normalization, normalized insertions satisfy
\[
 \frac{Z_{\alpha}[O]}{Z_{\alpha}[1]}
 =\frac{e^{k_\alpha\chi(M)}Z_0[O]}
        {e^{k_\alpha\chi(M)}Z_0[1]}
 =\frac{Z_0[O]}{Z_0[1]}.
\]
This is a factor cancellation, not a positivity or convergence theorem for a gravitational integral. Equivalently in a common Lorentzian fixed-history sector the completed action changes by a common scalar, producing an overall phase, while \eqref{symp} leaves continuous dynamical variations unaltered. A comparison of an absolute phase with a different sector is outside the contract. These equalities, or the common normalized observable-algebra description, yield identical outcome probabilities for every permitted preparation and normalized record. Equality of all adaptive transcript laws follows by sequential conditioning on past records: at every shared history the same choice rule and the same conditional probability law are used.

Let $S_0$ be the generalized entropy with zero Euler coupling and all common matter and other geometric counterterms retained. Equation \eqref{entropy} gives $S_{\mathrm{gen},\alpha}=S_0+k_\alpha\chi(\Sigma)$. This proves \eqref{alias}; the Euler number is locally constant under smooth topology-preserving embedding variations, so all such derivatives and same-topology differences are identical.
\end{proof}

In particular, the quantum area and quantum expansion in the convention of \cite[eqs.~(4)--(7)]{qpi} obey
\[
 \mathcal A_{Q,\alpha}=\mathcal A_{Q,0}+8\pi\alpha\chi(\Sigma),
 \qquad
 \Theta_\alpha(y)=\frac{4G\hbar}{\sqrt{h(y)}}
                \frac{\delta S_{\mathrm{gen},\alpha}}{\delta V(y)}
                =\Theta_0(y).
\]
Here $V(y)$ is the calibrated null displacement and $h$ the cut metric determinant. Thus the smooth kernel of derivatives used in quantum focusing, and generalized-second-law entropy differences along a smooth fixed-topology family, are insensitive to this term. No focusing theorem or generalized second law is proved here; the conclusion is their invariance to this additive contribution in this contract, not across singular changes of topology or minimization over different topologies.

If $\chi(\Sigma)\ne0$ and the admissible coupling interval has width $d_\alpha$, even exact data cannot recover the absolute entropy with worst-case absolute error smaller than
\begin{equation}
 \frac{\pi|\chi(\Sigma)|}{G\hbar}d_\alpha .
 \label{radius}
\end{equation}
Indeed take the two endpoint couplings (or limits for an open interval); by the triangle inequality on the common data at least half their target separation is unavoidable. This also bounds randomized expected absolute error, since the output law on the common data is the same. If $S_0$ is independently known, the midpoint attains this radius for the isolated Euler uncertainty. Otherwise it is only a lower bound. For $\chi(\Sigma)=0$ the entropy contribution vanishes although the coupling is still unidentified.

An application to interpreting an absolute-entropy certificate illustrates the scope. The conjectural quantum Penrose inequality \cite[eq.~(8)]{qpi} uses the generalized entropy on the appropriate future outgoing quantum lightsheet of a quantum marginally trapped cut, not an arbitrary exterior slice. If the same compared entropy prescription includes \eqref{entropy}, its squared reference mass $\hbar S_{\mathrm{gen}}/(4\pi G)$ has Euler shift $\alpha\chi(\Sigma)/(2G^2)$. The records in Theorem~\ref{fixed} do not fix that contribution. Comparing different couplings or renormalization prescriptions is \emph{not} a counterexample to the conjecture in a fixed theory; we make no claim about the range of parameters for which such an inequality applies.

\section{Trace normalization versus state calibration}
A conditional algebraic description makes the observation distinction transparent. For a fixed sector, suppose a common semifinite trace $\Tr_0$ and a normalized positive density $\rho_0$ with finite entropy represent the normalized state. Rescale the trace and density by
\[
 \Tr_\alpha=e^{k_\alpha\chi(\Sigma)}\Tr_0,\qquad
 \rho_\alpha=e^{-k_\alpha\chi(\Sigma)}\rho_0 .
\]
Then $\Tr_\alpha(\rho_\alpha)=1$ and $\Tr_\alpha(\rho_\alpha O)=\Tr_0(\rho_0 O)$ for every bounded observable. In contrast
\[
 -\Tr_\alpha(\rho_\alpha\log\rho_\alpha)
 =-\Tr_0(\rho_0\log\rho_0)+k_\alpha\chi(\Sigma).
\]
The logarithm identity holds on the density support; for relative entropy of two such densities in the same trace the constant in each logarithm cancels. Thus measuring a normalized state is not the same as calibrating a trace.

This elementary rescaling uses the relative trace factor of \cite[Eq.~(14)]{tsilioukas}, rather than establishing its four-dimensional gravitational realization. That result is stated for stationary Killing-horizon bifurcation surfaces and assumes (A) a type III$_1$ starting algebra with geometric modular boost flow, (B) agreement of algebraic and replica entropy including the constant in a common regulated completion, and (C) factoriality within sectors and a decomposable topology-preserving comparison algebra. In particular the matching in (B) remains open in four dimensions. The intrinsic geometric convention \eqref{entropy} does not require a new proof of this matching for moving cuts. An absolute trace convention (for example a prescribed normalized trace of a finite factor), an independent phase reference or a genuinely topology-changing operator is a different observation contract.

For finite direct sums, let the state assign probabilities $p_j$ to cut sectors and have within-sector trace densities as above. Using the direct-sum trace, its entropy is
\[
 S_\alpha=-\sum_j p_j\log p_j+\sum_j p_j S_{0,j}
               + k_\alpha\sum_j p_j\chi(\Sigma_j).
\]
This follows by writing each block as $p_j\rho_{j,\alpha}$ in the rescaled trace. It does not establish a law for $p_j$. Knowing all block-normalized states and $p_j$ does not by itself calibrate the trace factors.

\section{When cross-topology data identify the coupling}
Now change the observation contract by adding a \emph{conditional} sector-mixture experiment. Suppose there are finitely many accessible regulated Euclidean sectors $M_j$, with known Euler numbers $e_j=\chi(M_j)$, and positive baseline weights $W_j(s)$ independent of $\alpha$ at setting $s$. Assume an actual common sampling process and known relative readout response realize the probabilities
\begin{equation}
 P_\alpha(j\mid s)=
 \frac{W_j(s)e^{k_\alpha e_j}}{\sum_l W_l(s)e^{k_\alpha e_l}} .
 \label{law}
\end{equation}
The completed Euler action gives this multiplier for every history in a fixed sector, wherever the baseline sum exists. Equation \eqref{law} nevertheless requires a physical probability experiment and calibrated relative baseline weights; it is not a definition forced on arbitrary quantum gravity topology sums.

\begin{theorem}\label{sector}
If two calibrated accessible sectors satisfy $e_i\ne e_j$, their positive probability ratio at one setting identifies $\alpha$ exactly. If the log odds and log baseline ratio are observed with errors at most $\eta_o,\eta_w$, respectively, the corresponding reconstruction error is bounded by
\[
 \frac{G\hbar}{2\pi|e_i-e_j|}(\eta_o+\eta_w).
\]
If all accessible Euler numbers coincide there is no information about $\alpha$ in \eqref{law}. If unknown positive setting-independent preparation or exposure factors $q_j$ multiply the $W_j(s)$, all such observations, even over adaptive settings and combined with the fixed-sector normalized records, are invariant under
\begin{equation}
  \alpha\mapsto\alpha',\qquad
  q_j\mapsto q'_j\ \propto\ q_j e^{(k_\alpha-k_{\alpha'})e_j}.
 \label{gauge}
\end{equation}
The proportionality may enforce $\sum_j q'_j=1$.
\end{theorem}

\begin{proof}
Divide the two probabilities in \eqref{law} to eliminate their common normalization. The reconstruction is
\[
 \alpha=\frac{G\hbar}{2\pi(e_i-e_j)}
             \left[\log\frac{P_\alpha(i\mid s)}{P_\alpha(j\mid s)}
                   -\log\frac{W_i(s)}{W_j(s)}\right].
\]
Subtracting two log-ratio inputs gives the error bound. If all Euler numbers coincide, the common multiplier cancels. With the unknown factors present, \eqref{gauge} makes every unnormalized weight in the experiment proportional to its former value by one common factor. Hence all the normalized conditional probabilities agree at every setting; within-sector records agree by Theorem~\ref{fixed}. Again induction on conditional laws proves equality for adaptive settings. The transformed factors are positive; if a smaller admissible class has strict interior slack, at least sufficiently small shifts preserve legality by continuity.
\end{proof}

Only relative calibration is required; a common unknown scale cancels. Absolute probability errors cannot be converted uniformly to log errors near zero population without an additional lower bound. Conversely, adding more settings with the same unknown sector factors cannot defeat \eqref{gauge} even when baseline ratios change with the setting.

As a known thermodynamic example, in the spherical Hawking--Page comparison with fixed common boundary data, thermal AdS of topology $S^1\times B^3$ has Euler number zero whereas the smooth Euclidean black hole of topology $D^2\times S^2$ has Euler number two. Equation \eqref{weight} shifts their relative free energy by $-2k_\alpha/\beta$ when $\beta$ is inverse physical temperature. The corresponding topology-dependent free-energy correction is already discussed in \cite[Sec.~5.2]{liska}. It illustrates sensitivity of calibrated equilibrium weights, not a new phase-transition prediction or an assertion that arbitrary ensemble preparation supplies the same calibration.

Note the difference between the bulk Euler numbers $e_j$ in \eqref{law} and the cut Euler numbers $\chi(\Sigma_j)$ in \eqref{entropy}. In suitable compact circle-action settings the bulk number equals the sum over the fixed surfaces \cite[Lemma~1]{tsilioukas}. No unrestricted equality for arbitrary moving cuts or wedges is assumed. Nor is a count of connected components alone an Euler number.

\section{Conclusion}
The Euler coefficient is not a nuisance that normalized state and smooth entropy-derivative measurements can determine within a fixed topological sector. Absolute entropy has the exact ambiguity \eqref{alias}, with the isolated radius \eqref{radius}. Calibrated relative sector probabilities could determine the coefficient through the different Euler weights, but unknown preparation factors restore an exact invariance. This new observation-contract statement relies on the known topological entropy and completed-action identities rather than changing them. The missing physical ingredient for the positive identifiability result is an actual common ensemble and readout with independently calibrated relative non-Euler weights, or an independent measurement of relative trace normalization. Neither existence of such an ensemble nor four-dimensional replica/algebra matching is established here. The result is not an obstruction to measurements outside the contract or to a fixed-theory entropy inequality.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.

\end{document}